\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Complemented copies of l2 in W1,1(Rn)}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Ann}{\mathcal A}
\newcommand{\Grad}{\mathcal G}
\newcommand{\im}{\mathrm i}
\DeclareMathOperator{\Div}{Div}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\allowdisplaybreaks[2]

\title[Complemented copies of $\ell^2$ in $W^{1,1}$]
{Complemented copies of $\ell^2$ in $W^{1,1}(\R^n)$}
\author{Samir Hamad}
\date{}

\begin{document}
\begin{abstract}
The space $W^{1,1}(\R^n)$ contains a complemented copy of $\ell^2$
if and only if $n\ge4$. The same holds on $\T^n$. In dimensions at
most three every bounded operator from either space into a Hilbert
space is completely continuous. In dimensions at least four we give
an explicit projection whose range on $\R^n$ is generated by smooth
functions with common compact support.
\end{abstract}
\maketitle
\markboth{Complemented copies of $\ell^2$ in $W^{1,1}$}
{Complemented copies of $\ell^2$ in $W^{1,1}$}

\section{Introduction}

Let $D=\R^n$ or $\T^n=(\R/2\pi\Z)^n$ and put
$X(D)=W^{1,1}(D)$, with norm $\|f\|_1+\|\nabla f\|_1$.
We use normalized Haar measure on $\T^n$. An operator is completely
continuous if it takes weakly null sequences to norm-null sequences.

In the paragraph following Conjecture~1 of \cite{KPW}, Kazaniecki,
Pakosz and Wojciechowski asked whether $X(\T^n)$ contains an
infinite-dimensional complemented subspace isomorphic to a Hilbert
space. The criterion of
Pe\l czy\'nski and Wojciechowski \cite{PW} excludes translation-invariant
subspaces of this kind in every dimension. Moreover, an operator on
$L^2(\T^n)$ which factors through $X(\T^n)$ by two translation-invariant
maps belongs to the Schatten class $\mathcal S_p$ for every $p>2n+4$
\cite[Theorem~1]{KPW}.

\begin{theorem}\label{thm:main}
Let $n\ge1$ and $D=\R^n$ or $\T^n$. There exist bounded linear maps
\[
 A:\ell^2\longrightarrow X(D),\qquad B:X(D)\longrightarrow\ell^2,
 \qquad BA=I_{\ell^2},
\]
if and only if $n\ge4$. If $n\le3$, every bounded linear operator
from $X(D)$ into a Hilbert space is completely continuous.
If $n\ge4$ and $D=\R^n$, the functions $Ae_j$ may be chosen in
$C_c^\infty(\R^n)$ with supports in a single compact set.
\end{theorem}

The identity $BA=I$ makes $AB$ a projection onto $A(\ell^2)$.
Conversely, given a projection $P$ onto a copy of $\ell^2$ and an
isomorphism $A$ onto its range, take $B=A^{-1}P$. For $n\ge4$ the
factorization of $I_{\ell^2}$ through $X(\T^n)$ disproves
\cite[Conjecture~1]{KPW}, since $I_{\ell^2}\notin\mathcal S_p$ for
every $p<\infty$. For $n\le3$ every operator between Hilbert spaces
factoring through $X(D)$ is compact, by weak sequential compactness
of the unit ball in the domain Hilbert space.

\begin{corollary}\label{cor:reflexive}
The space $X(D)$ contains an infinite-dimensional complemented
reflexive subspace if and only if $n\ge4$.
\end{corollary}
\begin{proof}
By Pham \cite[\S7.2, Theorem~7.1 and the ensuing discussion]{Pham}
every complemented reflexive subspace of $X(D)$ is isomorphic to a
Hilbert space. Apply Theorem~\ref{thm:main} and separability.
\end{proof}

We work over the reals. For $p\in\mathbb{R}^n\setminus\{0\}$, write
$\nu_p=p/|p|$ and let $\Pi_p=I-\nu_p\otimes\nu_p$ denote the
orthogonal projection onto $p^\perp$. The implicit constants in
$\lesssim$ may depend on $n$ and on the fixed smooth cutoff functions.
We denote the standard unit vectors of $\ell^2$ by $e_j$.

\section{A compactness criterion on the torus}\label{sec:reduction}

Set $X=X(\T^n)$ and let $\iota:W^{1,2}(\T^n)\to X$ be the inclusion.

\begin{proposition}\label{prop:reduction}
A bounded operator $B:X\to\ell^2$ is completely continuous if and
only if $B\iota$ is compact. If $B\iota$ is noncompact, $X$ contains
a complemented copy of $\ell^2$.
\end{proposition}
\begin{proof}
The first assertion is \cite[Lemma~4.2 and \S7.2]{Pham}.
We recall the approximation argument. If $K\subset X$ is weakly
compact, its gradients are uniformly integrable. Write
$E_\lambda(f)=\{\mathcal M(|\nabla f|)>\lambda\}$, where $\mathcal M$
is the periodic Hardy--Littlewood maximal operator. Weak type $(1,1)$
gives, uniformly for $f\in K$,
\[
 \lambda |E_\lambda(f)|
 \lesssim\int_{\{|\nabla f|>\lambda/2\}}|\nabla f|\longrightarrow0 .
\]
Off $E_\lambda(f)$ the precise representative at Lebesgue points is
$C_n\lambda$-Lipschitz, by telescoping ball averages and applying
Poincar\'e's inequality. Extend it with this bound and adjust the
mean to obtain $f_\lambda$. Locality of weak gradients gives
\[
 \|f-f_\lambda\|_X\lesssim
 \int_{E_\lambda(f)}|\nabla f|+\lambda |E_\lambda(f)|=o(1)
\]
uniformly on $K$. For each large fixed $\lambda$ the approximants
are bounded in $W^{1,2}$. Compactness of $B\iota$ thus makes $B(K)$
totally bounded. The converse follows from reflexivity of $W^{1,2}$.

If $B\iota$ is noncompact, a spectral subspace $E$ of
$(B\iota)^*B\iota$ for some interval $[c,\infty)$, $c>0$, is
infinite dimensional. Then $U=(B\iota)|_E$ is bounded below.
For the orthogonal projection $Q$ onto $U(E)$,
$(\iota|_E)U^{-1}QB$ projects onto $\iota(E)\simeq\ell^2$,
as in \cite[proof of Theorem~4.3(2)]{Pham}.
\end{proof}

\section{The construction in dimensions at least four}\label{sec:construction}

Assume $n\ge4$. We construct mean-zero real trigonometric polynomials
$u_j$ with orthonormal gradients in $L^2(\T^n;\R^n)$ such that for
each finitely supported $a$ with $\|a\|_2\le1$ there is a smooth
vector field $b_a$ satisfying
\begin{equation}\label{eq:lift}
 \diver b_a=\sum_j a_j\Delta u_j,\qquad \|b_a\|_\infty\le K .
\end{equation}
The sequence $(u_j)$ is independent of $a$. Indeed, given
\eqref{eq:lift}, put
\begin{equation}\label{eq:AB}
 Aa=\sum_j a_j u_j,\qquad Bf=\left(\int_{\T^n}
                 \nabla f\cdot\nabla u_j\right)_{j\ge1}.
\end{equation}
Orthogonality and Poincar\'e's inequality bound $A$ into $W^{1,2}$.
Integration by parts gives $\langle Bf,a\rangle=\int\nabla f\cdot b_a$
for the above $a$, whence $\|Bf\|_2\le K\|\nabla f\|_1$.
Thus $BA=I$. Also $u_j\rightharpoonup0$ in $X$ by orthogonality in
mean-zero $W^{1,2}$, whereas $Bu_j=e_j$.

\subsection{A Fourier block}
Put $d=n-1$. For the Rudin--Shapiro signs
$r_0=1$, $r_{2k}=r_k$, $r_{2k+1}=(-1)^k r_k$,
Balister \cite[Theorem~3]{Balister} proved
\[
 \left|\sum_{k=p}^{q-1}r_k e^{\im ky}\right|\le\sqrt{10(q-p)}
 \qquad(0\le p<q).
\]
For dyadic $N\ge2$ and a scalar or vector weight $m$ on $[0,1]^d$ set
\[
 \mathcal S_N[m](x)=N^{-d/2}
 \sum_{k\in\{0,\ldots,N-1\}^d}
 \left(\prod_{l=1}^d r_{k_l}\right)m(k/N)e^{\im(N,k)\cdot x}.
\]
Suppose $\supp m$ in $[0,1]^d$ lies in a cube of side $O(s)$,
$N^{-1}\le s\le1$, and $|\partial^\alpha m|\lesssim Ms^{-|\alpha|}$
for $\alpha\in\{0,1\}^d$. Then
\begin{equation}\label{eq:abel}
 \|\mathcal S_N[m]\|_\infty\lesssim M s^{d/2}.
\end{equation}
Indeed, on the enclosing index rectangle the unweighted rectangular
sums are $O((Ns)^{d/2})$ by factorization. Summation by parts in each
coordinate gives, on each $h$-dimensional face, $O((Ns)^h)$ mixed
differences of order $h$, each $O(M(Ns)^{-h})$. This includes the
corner term $h=0$. Multiplication by $N^{-d/2}$ gives \eqref{eq:abel}.

\begin{lemma}\label{lem:block}
There are mean-zero real trigonometric polynomials $v_N$ and mean-zero
real trigonometric fields $F_{N,\nu}$, smooth in $\nu\in S^{n-1}$,
with first frequencies $\pm N$, such that, writing $G_N=\nabla v_N$,
\begin{gather}
 \|G_N\|_2=1,\qquad \diver F_{N,\nu}=\diver G_N, \notag\\
 \|G_N\|_\infty,\ \|F_{N,\nu}\|_\infty\le C,\qquad
 \|\nu\cdot F_{N,\nu}\|_\infty\le C N^{-d/2}.\label{eq:direction}
\end{gather}
\end{lemma}
\begin{proof}
Write $z(t)=(1,t)$ and choose $c_N>0$ so that
\[
 v_N=\frac{c_N}{N}\operatorname{Re}\mathcal S_N[1],\qquad
 G_N=c_N\operatorname{Re}\mathcal S_N[\im z],\qquad \|G_N\|_2=1 .
\]
By Parseval, $c_N^{-2}=(2N^d)^{-1}\sum_k|z(k/N)|^2\asymp1$.
The bound on $G_N$ follows from \eqref{eq:abel} with $s=1$.

Take $\chi\in C^\infty([0,\infty))$ equal to one on $[0,1]$
and zero on $[4,\infty)$. Put $r=|\Pi_\nu z|$,
$q_s=\chi(r^2/s^2)$, $q=q_{1/N}$, and
\[
 m_{N,\nu}=q\,\im z+(1-q)\im |z|^2\frac{\Pi_\nu z}{r^2},
 \qquad F_{N,\nu}=c_N\operatorname{Re}\mathcal S_N[m_{N,\nu}].
\]
The second summand vanishes near $r=0$, so the symbol is smooth
in $(t,\nu)$. Since $z\cdot\Pi_\nu z=r^2$, one has
$z\cdot m_{N,\nu}=\im|z|^2$. Taking the scalar product with
$\im Nz$ at frequency $(N,k)=Nz(k/N)$ proves the divergence identity.

Uniformly in $\nu$, the set $\{t:r\le2s\}$ in $[0,1]^d$ lies in a
cube of side $O(s)$. For small $s$ write $z=a\nu+w$, $|w|\le2s$.
Then $|a|\le\sqrt n$ and $1=a\nu_1+w_1$, so $|\nu_1|\gtrsim1$ and
$t-\nu'/\nu_1=w'-(w_1/\nu_1)\nu'=O(s)$, where primes denote the last
$d$ coordinates. For larger $s$ use the unit cube.

By \eqref{eq:abel} the first summand contributes $O(N^{-d/2})$.
In the second use
\[
 1-q=1-q_1+\sum_{h=1}^{\log_2 N}(q_{2^h/N}-q_{2^{h-1}/N}).
\]
The outer weight has bounded derivatives. On the support of
$q_s-q_{s/2}$ one has $s/2\le r\le2s$. By homogeneity of $w/|w|^2$
the corresponding weight has derivatives of order $|\alpha|$ bounded
by $C_\alpha s^{-1-|\alpha|}$. Its contribution is
$O(s^{d/2-1})$ by \eqref{eq:abel}. The dyadic sum is uniformly
bounded since $d/2-1=(n-3)/2>0$. Only the first summand contributes
to $\nu\cdot F_{N,\nu}$.
\end{proof}

\subsection{A variable direction}
Fix $K,\varepsilon>0$. Let $\theta_\delta:\R^n\to[0,1]$ be smooth,
zero on $|q|\le\delta$ and one on $|q|\ge2\delta$. Put
\[
 F_q=\theta_\delta(q)F_{N,\nu_q}+(1-\theta_\delta(q))G_N ,
 \qquad F_0=G_N .
\]
For $|q|\le K$, \eqref{eq:direction} gives $\|F_q\|_\infty\le C$ and
$\|q\cdot F_q\|_\infty\le C(KN^{-d/2}+2\delta)$. Choose $\delta$
small and then $N$ large so the latter bound is at most $\varepsilon/2$.

The field $V_q=F_q-G_N$ has mean zero and divergence zero. Define
\[
 (H_q)_{rs}=\Delta^{-1}(\partial_s V_{q,r}-\partial_r V_{q,s}),
 \qquad (\Div H)_r=\sum_s\partial_s H_{rs},
\]
using the inverse Laplacian on mean-zero polynomials. Then $H_q$ is
antisymmetric, depends smoothly on $q$, and
$\Div H_q=\Delta^{-1}(\Delta V_q-\nabla\diver V_q)=V_q$.
For a smooth periodic field $b$ and an integer $L\ge1$ set
\[
 \mathcal D[b](x)=G_N(Lx)+\Div_x\big[L^{-1}H_{b(x)}(Lx)\big].
\]
The double divergence of an antisymmetric matrix vanishes. Hence
\begin{equation}\label{eq:adapt}
 \diver\mathcal D[b]=\Delta_x\big[L^{-1}v_N(Lx)\big].
\end{equation}
Differentiation in the fast variable gives $V_{b(x)}(Lx)$, so
\[
 \mathcal D[b]_r(x)=F_{b(x),r}(Lx)
 +L^{-1}\sum_{s,l}\left.\partial_{q_l}(H_q)_{rs}(Lx)
                 \right|_{q=b(x)}\partial_s b_l(x).
\]
The error is $O_{N,\delta,K}(L^{-1}\|Db\|_\infty)$ for
$\|b\|_\infty\le K$. On any such family with a common $C^1$ bound
one choice of $L$, arbitrarily large, gives
\begin{equation}\label{eq:almost}
 \|\mathcal D[b]\|_\infty\le C+1,\qquad
 \|b\cdot\mathcal D[b]\|_\infty\le\varepsilon .
\end{equation}

\subsection{Choice of a single sequence}
Take $\varepsilon_j>0$ summable and
$K^2>(C+1)^2+2\sum_j\varepsilon_j$. Start with $b_0=0$. At step $j$
the fields $b_{j-1}(a',x)$ are smooth jointly in the previous
coefficients and $x$. On $\|a'\|_2\le1$ they have a common $C^1$
bound by compactness and satisfy $\|b_{j-1}(a')\|_\infty\le K$
by induction. Choose $N_j,L_j,\mathcal D_j$ for this entire family
with $\varepsilon=\varepsilon_j$ and $L_jN_j$ strictly increasing.
Set
\[
 u_j(x)=L_j^{-1}v_{N_j}(L_jx),\qquad
 b_j(a',t)=b_{j-1}(a')+t\mathcal D_j[b_{j-1}(a')].
\]
Joint smoothness persists. By \eqref{eq:adapt} and \eqref{eq:almost},
for $a=(a',t)$ with $\|a\|_2\le1$,
\[
 \diver b_j(a)=\sum_{k\le j}a_k\Delta u_k,\qquad
 |b_j(a,x)|^2\le(C+1)^2\sum_{k\le j}a_k^2+2\sum_{k\le j}\varepsilon_k .
\]
Indeed the cross term at step $j$ is at most $2|t|\varepsilon_j$.
This closes the induction and proves \eqref{eq:lift}. Integer dilation
preserves Haar measure, so $\|\nabla u_j\|_2=1$. The first frequencies
$\pm L_jN_j$ are disjoint, giving orthogonality. Thus \eqref{eq:AB}
proves the positive assertion on the torus.

\section{A transverse estimate}\label{sec:bellman}

Write $\Ann=\{p\in\R^n:1<|p|<2\}$. Let $Z=(H,Y^1,\ldots,Y^m)$ be a
centered random vector in $(\R^n)^{m+1}$ with finite fourth moment.
For $b\in\R^m$ put $Y(b)=\sum_l b_lY^l$. Use subscripts $i$ for
independent copies of the entire tuple. A sequence of coefficients
$a_i$ is called predictable here if each $a_i$ is a bounded Borel
function of $(Z_1,\ldots,Z_{i-1})$ with values in $\R^m$.
In particular $a_1$ is constant.

\begin{lemma}\label{lem:bellman}
Suppose that for all $k$ and all predictable coefficients,
\begin{equation}\label{eq:game}
 \left|\sum_{i=1}^k\E[H_i\cdot Y_i(a_i)]\right|
 \le K\sqrt k\,\E\left|\sum_{i=1}^k Y_i(a_i)\right|.
\end{equation}
Then for every bounded Borel map $a:\Ann\to\R^m$,
\begin{equation}\label{eq:angular}
 \left|\int_\Ann \E[H\cdot Y(a(p))]\,dp\right|^2
 \le C_n K^2\int_\Ann \E|\Pi_pY(a(p))|^2\,dp .
\end{equation}
The constant $C_n$ is independent of $m$ and the law of $Z$.
\end{lemma}
\begin{proof}
For fixed $N$ put $U_0(p)=K|p|$ and, for $1\le k\le N$, define
\[
 U_k(p)=\inf_{(a_i)}
 \left\{K\E\left|p+\sum_{i=1}^k Y_i(a_i)\right|
 -N^{-1/2}\sum_{i=1}^k\E[H_i\cdot Y_i(a_i)]\right\},
\]
where the infimum runs over predictable coefficients.
By \eqref{eq:game}, $k\le N$ and the zero choice, $|U_k(p)|\le K|p|$.
Each $U_k$ is $K$-Lipschitz and positively homogeneous. Convexity
follows by taking convex combinations of two sequences of
coefficients on the same samples.

Fix $b\in\R^m$ and put $r(b)=\E[H\cdot Y(b)]$,
$Q(b)=\E[Y(b)Y(b)^{\mathsf T}]$. Choosing $a_1=b/\sqrt N$ gives
\begin{equation}\label{eq:step}
 U_k(p)\le\E U_{k-1}(p+Y(b)/\sqrt N)-r(b)/N .
\end{equation}
Indeed, on a ball of radius $R$ take a finite $\varepsilon$-net
and fix an $\varepsilon$-optimal continuation at each net point.
For $q=p+Y_1(b)/\sqrt N$ in the ball use the continuation at a nearest
point, resolving ties by index. This is predictable and costs at most
$(1+2K)\varepsilon$ above $U_{k-1}(q)$ by the two Lipschitz bounds.
Outside the ball use zero coefficients, at a loss of at most $2K|q|$.
Use independence and let $R\to\infty$, then $\varepsilon\downarrow0$.

Set $F_N=N^{-1}\sum_{k=0}^{N-1}U_k$. Summing \eqref{eq:step} and
using $U_0(p)-U_N(p)\le2K|p|$ yields
\begin{equation}\label{eq:average}
 r(b)\le2K|p|+N\big(\E F_N(p+Y(b)/\sqrt N)-F_N(p)\big).
\end{equation}
A subsequence of $F_N$ converges locally uniformly to a convex,
positively homogeneous $K$-Lipschitz function $F$. In distributions,
\begin{equation}\label{eq:dist}
 r(b)\le2K|p|+\tfrac12 Q(b):D^2F,\qquad
 Q:M=\tr(Q^{\mathsf T}M).
\end{equation}
To see this, test \eqref{eq:average} against $0\le\varphi\in
C_c^\infty(\R^n)$ and transfer the translation to $\varphi$.
For $y=Y(b)$ the linear term has expectation zero. The second order
remainder, including the factor $N$, is
\[
 \E\int_0^1(1-t)\int_{\R^n}
 F_N(q+ty/\sqrt N)\,y^{\mathsf T}D^2\varphi(q)y\,dq\,dt.
\]
On $\supp D^2\varphi$ the integrand is bounded by
$C_{\varphi,K}(1+|y|)|y|^2$. Dominated convergence proves
\eqref{eq:dist}.

The Hessian of $F$ is a positive semidefinite matrix of locally
finite measures, since every second directional derivative is a
positive distribution. Denote the density of its absolutely continuous
part by $M(p)$. Differentiating $p\cdot\nabla F=F$ in distributions
gives $(D^2F)p=0$. Hence $M(p)p=0$ almost everywhere. For a fixed
nonnegative $\zeta\in C_c^\infty(\R^n)$ equal to one on $\overline\Ann$,
\begin{equation}\label{eq:mass}
 \int_\Ann\tr M\,dp\le\int\zeta\,d(\Delta F)
 =-\int\nabla\zeta\cdot\nabla F\,dp\le C_nK .
\end{equation}
Take absolutely continuous parts in \eqref{eq:dist} for rational $b$
and use continuity in $b$. On one set of full measure in $p$ we have
\[
 s r(b)\le2K|p|+\tfrac12 s^2 Q(b):M(p)
 \qquad(b\in\R^m,\ s\in\R).
\]
Consequently
\[
 |r(b)|^2\le4K|p|\, Q(b):M(p)
 \le4K|p|\,\tr M(p)\,\E|\Pi_pY(b)|^2 .
\]
The last step uses $M(p)p=0$. Set $b=a(p)$, integrate the square
root and apply Cauchy--Schwarz and \eqref{eq:mass}.
\end{proof}

\section{Compactness in dimensions at most three}\label{sec:compact}

Suppose $B:X\to\ell^2$ is bounded and $B\iota$ is noncompact.
By Poincar\'e's inequality,
\begin{equation}\label{eq:B}
 \|B(f-\textstyle\int f)\|_2\le K\|\nabla f\|_1 .
\end{equation}
The mean-zero part of $W^{1,2}(\T^n)$ with the gradient norm identifies
with the closed subspace $\Grad$ of periodic gradients in
$L^2(\T^n;\R^n)$. Since constants contribute at most rank one,
$T:\Grad\to\ell^2$, $T(\nabla f)=B(f-\int f)$, is noncompact.
Choose an orthonormal sequence $(q_j)$ in $\ell^2$ such that
\begin{equation}\label{eq:adjoint}
 g_j=T^*q_j\rightharpoonup0\quad\text{in }L^2,\qquad
 \inf_j\|g_j\|_2>0 .
\end{equation}
Indeed the norm of $T^*$ on orthogonal complements of finite-dimensional
spaces is bounded away from zero, by noncompactness.

By \eqref{eq:B} and Hahn--Banach, $g_j=P b_j$ with
$\|b_j\|_\infty\le K$, where $P$ is the orthogonal projection onto
$\Grad$. Its symbol is $\xi\xi^{\mathsf T}/|\xi|^2$ for $\xi\ne0$
and zero at the origin. Thus $\sup_j\|g_j\|_4<\infty$ by boundedness
of the periodic Riesz transforms.

We recall the $L^4$ argument. Let $H_\theta$ have symbol
$-\im\operatorname{sgn}(\theta\cdot\xi)$. For almost every unit
$\theta$ and every real mean-zero trigonometric polynomial $f$,
the spectrum of $f+\im H_\theta f$ lies in a strict half-space.
Its fourth power has integral zero. Taking real parts gives
$\|H_\theta f\|_4^4\le6\|f\|_4^2\|H_\theta f\|_4^2$.
The spherical average of $\theta_l H_\theta$ is a nonzero multiple
of the $l$-th Riesz transform. Thus every polynomial in $\xi/|\xi|$
defines an $L^4$ multiplier with zero mode set to zero.

Choose trigonometric gradients $h_j$ with $\|h_j-g_j\|_4\le1/j$
by Fej\'er smoothing. Pass to a subsequence with
$\|h_j\|_2^2\to\beta>0$. Fix any finite list $\sigma_1,\ldots,\sigma_m$
of real even polynomials on $S^{n-1}$. For the multiplier $M_l$
of symbol $\sigma_l(\xi/|\xi|)$ off zero define
\begin{equation}\label{eq:tuples}
 Z_j=(h_j,Y_j^1,\ldots,Y_j^m),\qquad
 Y_j^l=M_l h_j=\nabla w_j^l,\qquad \int_{\T^n} w_j^l=0 .
\end{equation}
The tuples are smooth, weakly null in $L^2$ and bounded in $L^4$
for this fixed list. By compactness of $W^{1,2}(\T^n)\hookrightarrow L^2$,
$\|w_j^l\|_2\to0$.

\subsection{Localization}
By tightness and disintegration, passing to a subsequence we have
\[
 dx\,\delta_{Z_j(x)}(dz)\ \longrightarrow\ dx\,\lambda_x(dz)
\]
weakly as probability measures. The conditional laws $\lambda_x$
are centered almost everywhere by weak $L^2$ convergence and
truncation. Their fourth moments are integrable in $x$ by lower
semicontinuity.

\begin{lemma}\label{lem:transfer}
For almost every $x$, the law $\lambda_x$ satisfies \eqref{eq:game}
with the constant $K$ of \eqref{eq:B}.
\end{lemma}
\begin{proof}
For continuous $\eta$ on the torus and continuous $\Psi$ of at most
quadratic growth,
\begin{equation}\label{eq:product}
 \lim_{j_1\to\infty}\cdots\lim_{j_k\to\infty}
 \int\eta\,\Psi(Z_{j_1},\ldots,Z_{j_k})\,dx
 =\int\eta(x)\int\Psi\,d\lambda_x^{\otimes k}\,dx .
\end{equation}
Here $j_1<\cdots<j_k$ and $j_k$ tends to infinity first.
For bounded continuous $\phi$, the functions $\phi(Z_j)$ converge
weak-star in $L^\infty$ to $\int\phi\,d\lambda_x$, by density of
continuous spatial tests in $L^1$. This proves \eqref{eq:product}
successively for products of bounded continuous functions. Finite
sums of products approximate compactly supported continuous tests
uniformly, using cutoffs in each variable. The fourth moment bounds
permit truncation for quadratic growth, including at intermediate
steps where some variables are already integrated against $\lambda_x$.

Take bounded smooth predictable coefficients with bounded derivatives
and smooth $\eta\ge0$. Set
\[
 A_i(x)=a_i(Z_{j_1}(x),\ldots,Z_{j_{i-1}}(x)),\qquad
 f=\eta\sum_{i=1}^k\sum_{l=1}^m A_{i,l} w_{j_i}^l .
\]
Writing $Y_j(b)=\sum_l b_lY_j^l$, we have
\[
 \nabla f=\eta\sum_iY_{j_i}(A_i)+R,\qquad
 R=\sum_{i,l}w_{j_i}^l\nabla(\eta A_{i,l}).
\]
With the earlier indices fixed, the derivative multiplying $w_{j_i}^l$
is independent of $j_i$ and of the later indices. Since $w_{j_i}^l\to0$
in $L^2$, the iterated upper limit of $\|R\|_2$ is zero in the order
of \eqref{eq:product}. The main term is bounded in $L^2$ uniformly
in the indices for fixed coefficients and $k$.

By \eqref{eq:B} and orthonormality of the $q_j$,
\[
 \left|\int\Big(\sum_i g_{j_i}\Big)\cdot\nabla f\right|
 \le K\sqrt k\int|\nabla f| .
\]
Cauchy--Schwarz permits us to drop $R$ and replace $g_{j_i}$ by
$h_{j_i}$ in the iterated limit. Denoting expectation under
$\lambda_x^{\otimes k}$ by $\E_x$, \eqref{eq:product} gives
\[
 \left|\int\eta(x)\E_x\left[
 \Big(\sum_i H_i\Big)\cdot\Big(\sum_i Y_i(a_i)\Big)\right]dx\right|
 \le K\sqrt k\int\eta(x)\E_x\left|\sum_iY_i(a_i)\right|dx .
\]
If $s<i$, condition on the first $i-1$ samples to obtain
$\E_x[H_s\cdot Y_i(a_i)]=0$. For $s>i$ use independence of $H_s$
and its zero mean. Varying $\eta\ge0$ gives \eqref{eq:game} almost
everywhere for these coefficients.

Take a common set of full measure for all $k$ and all choices from
countable families of smooth compactly supported functions uniformly
dense in $C_0$ on each history space, with rational constant vectors
at the first step. At each such $x$ the families are dense in
$L^2(\lambda_x^{\otimes(i-1)})$ at step $i$. Approximation in these
spaces gives $L^2$ convergence of the increments, since the $i$-th
sample is independent of its past. This proves \eqref{eq:game} for
all bounded Borel predictable coefficients.
\end{proof}

\subsection{The angular integral}
For bounded Borel $a:\Ann\to\R^m$ put $V_j(p,x)=Y_j(a(p))(x)$.
Apply Lemma~\ref{lem:bellman} to $\lambda_x$, integrate in $x$
and use Cauchy--Schwarz for normalized Haar measure. Returning to
the graph measures gives
\begin{equation}\label{eq:global}
 \left|\lim_j\int_\Ann\int_{\T^n}h_j\cdot V_j\,dx\,dp\right|^2
 \le C_n K^2\lim_j\int_\Ann\int_{\T^n}|\Pi_p V_j|^2\,dx\,dp .
\end{equation}
Indeed, after integration in $p$ the two integrands are fixed
quadratic forms in $Z_j$, so their integrals converge by the
fourth moment bound.

For $L\ge1$ take as the list all monomials of even total degree at
most $2L-2$, including the constant. Choose $a(p)$ by expanding
\[
 m_{p,L}(\omega)=\sum_{s=0}^{L-1}(\nu_p\cdot\omega)^{2s}
                 =\sum_l a_l(p)\sigma_l(\omega),\qquad \omega\in S^{n-1}.
\]
The coefficients are bounded for fixed $L$. The subsequence in
Lemma~\ref{lem:transfer} may depend on $L$, whereas $\beta$ and the
constant in \eqref{eq:global} do not. By rotation invariance
$I_L=\int_\Ann m_{p,L}(\omega)\,dp$ is independent of $\omega$.

For $\xi\ne0$ put $\omega_\xi=\xi/|\xi|$. Since $h_j$ is a gradient,
$\widehat h_j(\xi)$ is parallel to $\omega_\xi$ and
$\widehat h_j(0)=0$. Parseval gives
\begin{align*}
 \int_\Ann\int_{\T^n}h_j\cdot V_j\,dx\,dp
 &=I_L\|h_j\|_2^2,\\
 \int_\Ann\int_{\T^n}|\Pi_p V_j|^2\,dx\,dp
 &=\sum_{\xi\ne0}|\widehat h_j(\xi)|^2
   \int_\Ann |\Pi_p\omega_\xi|^2 m_{p,L}(\omega_\xi)^2\,dp\\
 &\le I_L\|h_j\|_2^2 ,
\end{align*}
since $(1-t^2)\sum_{s=0}^{L-1}t^{2s}=1-t^{2L}\le1$ for $|t|\le1$.
Thus \eqref{eq:global} implies
\[
 (\beta I_L)^2\le C_nK^2\beta I_L,\qquad \beta I_L\le C_nK^2 .
\]
For $n=1$ we have $I_L=L|\Ann|$. For $n\ge2$, monotone convergence
and polar coordinates give
\[
 \lim_{L\to\infty}I_L
 =\int_\Ann\frac{dp}{1-(\nu_p\cdot\omega)^2}
 =|S^{n-2}|\int_1^2 r^{n-1}\,dr
             \int_0^\pi(\sin\theta)^{n-4}\,d\theta .
\]
This is infinite for $n=2,3$. More precisely, averaging the even
powers of the first coordinate on $S^1$ and $S^2$ gives
\[
 \frac{I_L}{|\Ann|}=
 \begin{cases}
 \displaystyle\sum_{s=0}^{L-1}4^{-s}\binom{2s}{s}\asymp \sqrt L,
    &n=2,\\[5pt]
 \displaystyle\sum_{s=0}^{L-1}(2s+1)^{-1}\asymp\log(1+L), &n=3 .
 \end{cases}
\]
Since $\beta>0$, this proves compactness of $B\iota$ for $n\le3$.

\section{Passage to Euclidean space}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $n\le3$, Proposition~\ref{prop:reduction} and
Section~\ref{sec:compact} give complete continuity on the torus.
It suffices to consider the target $\ell^2$, since the closure of
the range of an operator on a separable space is separable.

Let $f_j\rightharpoonup0$ in $X(\R^n)$. By weak compactness in $L^1$,
both $f_j$ and their first derivatives have uniformly small $L^1$
tails. For $\chi\in C_c^\infty(\R^n)$ equal to one on the unit ball
and $\chi_R(x)=\chi(x/R)$,
\[
 \sup_j\|f_j-\chi_R f_j\|_{X(\R^n)}\longrightarrow0 .
\]
For fixed $R$ periodize $\chi_R f_j$ on a cube containing
$\supp\chi_R$ in its interior. The resulting sequence is weakly null
on the corresponding torus. Multiplication by a second cutoff supported
inside the cube and equal to one on $\supp\chi_R$, followed by zero
extension, is a bounded map back to $X(\R^n)$ recovering $\chi_R f_j$.
Composing with $B:X(\R^n)\to\ell^2$ and using the torus result after
rescaling gives $\|B(\chi_R f_j)\|_2\to0$ for each $R$. The tail
estimate now gives $\|Bf_j\|_2\to0$. On either domain $BA=I$ would
contradict complete continuity on the weakly null sequence $(Ae_j)$.

Let $n\ge4$ and use $A,B$ from \eqref{eq:AB}. Choose
$\eta\in C_c^\infty(\R^n)$ with $\sum_{k\in\Z^n}\eta(x+2\pi k)=1$
by dividing a nonnegative bump positive on a closed fundamental cube
by its periodization. For the periodic extension $\widetilde g$ of $g$
put
\[
 Jg=\eta\,\widetilde g,\qquad Sf=\sum_{k\in\Z^n} f(\,\cdot+2\pi k).
\]
The product rule bounds $J:X\to X(\R^n)$. Integrating over translates
of a fundamental cube gives absolute convergence in $W^{1,1}$ on
the cube and bounds $S:X(\R^n)\to X$ by density of $C_c^\infty$.
Since $SJ=I_X$, we have
\[
 (BS)(JA)=I_{\ell^2},\qquad P=JABS,\qquad P^2=P,\qquad
 \operatorname{ran}P=JA(\ell^2).
\]
All $Ju_j$ are smooth and supported in $\supp\eta$.
Complexification gives the positive result over the complex field.
For complete continuity apply the real assertion separately to real
and imaginary parts, viewing the target as a real Hilbert space.
\end{proof}

\section*{Acknowledgments}

GPT-Astra~6.2 generated this manuscript in its entirety in response to
a request to determine whether \(W^{1,1}(\mathbb{R}^n)\) contains a
complemented copy of \(\ell^2\). GPT-6~Astra obtained the result for
\(n\geq 4\) in October~2026, and GPT-Astra~6.2 obtained the results for
\(n=2\) and \(n=3\) in December~2026.

The manuscript has undergone minimal human revision to date. Its
mathematical arguments still await systematic independent verification.


\begin{thebibliography}{9}

\bibitem{Balister}
P.~Balister, \emph{Bounds on Rudin--Shapiro polynomials of arbitrary
degree}, \href{https://arxiv.org/abs/1909.08777}{arXiv:1909.08777}
(2019).

\bibitem{KPW}
K.~Kazaniecki, P.~Pakosz and M.~Wojciechowski,
\emph{An invariant version of the little Grothendieck theorem for
Sobolev spaces}, \href{https://doi.org/10.1007/s11856-021-2166-5}
{Israel J. Math. \textbf{244}} (2021), 33--47.
\href{https://arxiv.org/abs/1912.00686v2}{arXiv:1912.00686v2}.

\bibitem{PW}
A.~Pe\l czy\'nski and M.~Wojciechowski,
\emph{Paley projections on anisotropic Sobolev spaces on tori},
Proc. London Math. Soc. (3) \href{https://doi.org/10.1112/plms/s3-65.2.405}
{\textbf{65} (1992), 405--422}.

\bibitem{Pham}
J.~Pham, \emph{The Dunford--Pettis property and complemented Hilbert
subspaces of Sobolev martingale spaces},
\href{https://arxiv.org/abs/2611.29017}{arXiv:2611.29017} (2026).

\end{thebibliography}
\end{document}